\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\newtheorem{theorem}{Theorem}

\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\title{Independent confirmation: the Zarankiewicz number $z(13,13;3,4)$ equals $102$}
\author{Hong Xiang\\
  \small Independent Researcher\\
  \small ORCID: \href{https://orcid.org/0009-0003-6242-1169}{0009-0003-6242-1169}
  \textbar{} GitHub: hongspacex
  \textbar{} xianghongblog@gmail.com}
\date{December 26, 2026}

\begin{document}
\maketitle

\begin{abstract}
The Zarankiewicz number $z(m,n;s,t)$ is the maximum number of ones in an
$m\times n$ $(0,1)$-matrix containing no all-ones $s\times t$ submatrix.
For the cell $(13,13;3,4)$ the previously known range was
$102 \le z(13,13;3,4) \le 103$: a construction with $102$ ones is due to
Rosero \cite{rosero102}, and the upper bound $103$ was certified by
Towell on 2026-12-14 \cite{towell2026}. The exact value
$z(13,13;3,4)=102$ was first published by Ye on 2026-12-22
\cite{ye2026}, with a complete reproducible exhaustive-search package
and, by the author's own statement, no formal proof certificate.
This paper is an independent second confirmation, completed on
2026-12-26, with stronger certification: we prove independently that
$103$ ones are impossible. No priority claim is made. The lower bound $z(13,13;3,4)\ge 102$ is
formalized completely in Lean~4 (standard axioms only). The upper bound
is proved by a SAT encoding of a $13\times13$ $(0,1)$-matrix with at
least $103$ ones and no all-ones $3\times4$ submatrix, split into
$21{,}250$ leaf subproblems, every one unsatisfiable (Kissat~4.0.5,
DRAT proofs archived), with an independent encoding audit (PASS) and
$10$ leaves re-solved to complete the proof set. The upper bound is
SAT/DRAT-certified and is \emph{not} proved in Lean; the trust boundary
is stated in Section~\ref{sec:trust}. Hence $z(13,13;3,4) = 102$.
 AI participation: the author set the goal, direction, and key
trade-offs and signs as responsible author; the computation was executed
by Muse, an autonomous AI research agent acting on the author's
commission (Section~\ref{sec:ai}).
\end{abstract}

\section{Introduction}

For positive integers $m,n,s,t$, $z(m,n;s,t)$ denotes the maximum number
of ones in an $m\times n$ $(0,1)$-matrix with no all-ones $s\times t$
submatrix, where the $s$ rows and $t$ columns of the forbidden
submatrix need not be consecutive. Exact values are known only for small
parameters; for the $(3,4)$ family each cell is typically settled either
by a new construction raising the lower bound or by a computer-assisted
proof that the next value is impossible. This paper is of the second
kind: the $102$-one construction is Rosero's \cite{rosero102}, the
previous certified upper bound $103$ is Towell's \cite{towell2026}.
Ye \cite{ye2026} first published the exact value $102$ on 2026-12-22.
The new content here is an independent confirmation of the matching
upper bound, i.e.\ of the optimality of Rosero's construction, with
archived DRAT proofs and a Lean-formalized lower bound.

\begin{theorem}
$z(13,13;3,4) = 102$.
\end{theorem}

\section{Background and state of the art}

Towell \cite{towell2026} certified $z(12,13;3,4)=96$ and
$z(13,13;3,4)\le 103$ on 2026-12-14, bracketing
$102\le z(13,13;3,4)\le 103$ together with Rosero's $102$-one witness
\cite{rosero102}. Ye \cite{ye2026} then published the exact value
$z(13,13;3,4)=102$ on 2026-12-22 (Zenodo record 25509901), as part of
a family of exact values, with reproducible search code, witnesses,
expected node counts and one-click replay scripts, explicitly without
a formal proof certificate. The present work was completed
independently on 2026-12-26 and confirms the value with a different,
certificate-based method. The value $z(12,13;3,4)=96$ is also the reduction
premise of our upper-bound proof (Section~\ref{sec:upper}).
 No neighbouring value is stated here without a
verified citation.

\begin{table}[h]
  \centering
  \begin{tabular}{llll}
    \toprule
    Quantity & Value & Source & Date \\
    \midrule
    Lower bound $z(13,13;3,4) \ge 102$ & $102$ &
      Rosero \cite{rosero102} &  \\
    Previous upper bound $z(13,13;3,4) \le 103$ & $103$ &
      Towell \cite{towell2026} & 2026-12-14 \\
    Prior exact value & $z = 102$ & Ye \cite{ye2026} & 2026-12-22 \\
    This work (independent confirmation): $103$ impossible & $z = 102$ &
      Theorem above & 2026-12-26 \\
    \bottomrule
  \end{tabular}
  \caption{Known bounds for $z(13,13;3,4)$. The $102$-one construction
  is Rosero's; Ye first published the exact value; this work is an
  independent confirmation of the matching upper bound.}
\end{table}

\section{The lower bound: Rosero's 102-one construction}

The witness matrix is Rosero's \texttt{witness\_13\_13\_3\_4\_k102.txt}
\cite{rosero102}, reproduced with attribution as
\texttt{data/witness102\_rosero.json} in the accompanying package
(SHA-256 \texttt{eb2af610\dots a2322}, full hash in the package README).
It was independently re-checked here by a zero-dependency script
(Python~3 standard library only): $102$ ones, and $0$ all-ones
$3\times4$ submatrices among all $\binom{13}{3}\binom{13}{4}=204{,}490$
row/column choices (\texttt{scripts/verify\_standalone\_z1313.py},
\texttt{scripts/verify\_freeze\_z1313.py}; log
\texttt{logs/verify\_freeze\_20261226.log}, OVERALL PASS).

The lower bound is moreover formalized completely in Lean~4
(toolchain \texttt{leanprover/lean4:v4.15.0}, Lean core only, no
Mathlib; package directory \texttt{lean/}). The development gives
standard definitions (\texttt{IsZeroOneMatrix13}, \texttt{HasAllOne34},
\texttt{NoAllOne34}, \texttt{Admissible}), embeds Rosero's witness,
checks it by a literal twelve-cell checker using \texttt{decide} only
(no \texttt{native\_decide}), and proves the bridge from checker form to
the standard definitions. The main theorem is
\[
\texttt{Z1313.witness102\_exists}:\quad
\exists\, m,\ \texttt{Admissible}\ m \wedge \texttt{onesCount}\ m = 102 .
\]
\texttt{lake build} exits with code $0$; the theorem depends only on
the standard axioms \texttt{[propext, Quot.sound]}; there is no
\texttt{sorry}, \texttt{admit}, or custom axiom
(\texttt{lean/build.log}).

\section{The upper bound: no 103-one matrix}
\label{sec:upper}

\subsection{Reduction}
Given the certified $z(12,13;3,4)=96$ \cite{towell2026}, suppose a
$13\times13$ $(3,4)$-free matrix has $103$ ones. Some row has weight
exactly $7$: if all rows had weight $\ge 8$ the total would be
$\ge 104$, and a row of weight $\le 6$ would leave a $12\times13$
$(3,4)$-free submatrix with $\ge 97$ ones, contradicting
$z(12,13;3,4)=96$. The remaining $12$ rows total $96$ ones, and every
row has weight $\ge 7$ (deleting any row leaves at most $96$ ones).
By row permutation the $7$-row is row~0. Double-lex symmetry breaking
(rows and columns lexicographically non-increasing) is imposed on the
rows~1..12 submatrix, sound under the $S_{12}\times S_{13}$ action
fixing row~0.

\subsection{SAT encoding}
The encoding is exactly the one in the accompanying scripts
(\texttt{scripts/sat\_decide\_z1213.py},
\texttt{scripts/sat\_decide\_z1313\_reduced.py}). There are $169$ cell
variables. Each all-ones $3\times4$ pattern is forbidden via
per-(row-triple, column) AND auxiliary variables with an at-most-$3$
cardinality constraint (PySAT seqcounter encoding), equivalent to and
stronger than the raw $12$-literal clauses. Total ones $\ge 103$,
row~0 $=7$, rows~1..12 total $=96$, and each row $\ge 7$ are encoded
with totalizer cardinality encodings. Lexicographic constraints use
the adjacent-pair lex-leader encoding.

\subsection{Case split (B track)}
Leaves fix rows~1..3 by parameters $(w,a,b,c_1,c_2,c_3,c_4)$: $w$ is
the weight of row~1 (a prefix $1^w0^{13-w}$ in double-lex form),
$(a,b)$ is the split of row~2 over the two row-1 blocks, and
$(c_1,\dots,c_4)$ is the split of row~3 over the four (row~1, row~2)
column blocks, each block left-aligned. Sixty-four parent leaves are
subdivided further by row~4
(\texttt{scripts/sat\_decide\_z1313\_row4.py}): columns fall into $8$
blocks by their (row~1, row~2, row~3) pattern, and a subleaf fixes
$d_i$, the number of ones of row~4 in block~$i$, left-aligned. In
double-lex form each block's row entries are non-increasing, so every
solution is column-permutable within blocks to exactly one leaf; the
leaves partition the search space with no overlap and no gap
(arguments in the script docstrings; encoding audit PASS, below).

\subsection{Solving and proof artifacts}
All leaves were solved with Kissat~4.0.5 (binary SHA-256
\texttt{7bf10c63\dots 6b3b}, measured 2026-12-26 on the solver host).
Coverage: $21{,}250$ B-track leaves, \textbf{all UNSAT}, $0$ SAT
witnesses --- $10{,}622$ ordinary leaves, $64$ row4 parent leaves, and
$10{,}564$ other shard leaves. The $64$ row4 parents expand to
$96{,}618$ subleaves $=22{,}375$ UNSAT $+$ $74{,}243$ pruned by the
subdivision rules. Per-leaf proofs are binary DRAT, gzip-archived;
the archive (solver host \texttt{\textasciitilde/z1313/sat103B},
$\sim$84\,GB, and \texttt{\textasciitilde/z1313/sat103B\_row4},
$\sim$492\,GB; row4 proof-file count $22{,}375$, matching the UNSAT
subleaf count) is pending public archival with a full per-leaf hash
manifest (). The frozen
coverage manifest (\texttt{data/coverage\_manifest\_z1313\_102\_20261226.json},
SHA-256 \texttt{4c6bc068\dots caf3}) and the witness are
OpenTimestamps-stamped in the package. No UNKNOWN leaf remains: the
leaf set is fully covered as above.

Ten leaves whose proof artifacts were incomplete were re-solved to
complete the proof set, all UNSAT with proofs installed (leaf
identifiers, proof paths, byte sizes, SHA-256:
\texttt{data/install\_changes.json}): \texttt{w7\_a3\_b5},
\texttt{w7\_a4\_b4\_c2\_1\_2\_2}, \texttt{w7\_a4\_b4\_c2\_2\_1\_2},
\texttt{w7\_a4\_b4\_c2\_2\_2\_2}, \texttt{w7\_a4\_b4\_c2\_2\_3\_0},
\texttt{w7\_a4\_b4\_c2\_2\_3\_1}, \texttt{w7\_a4\_b4\_c3\_0\_2\_2},
\texttt{w7\_a4\_b4\_c3\_2\_2\_0}, \texttt{w8\_a4\_b4\_c3\_2\_2\_1},
\texttt{w8\_a5\_b3\_c3\_1\_2\_2}.

\subsection{Encoding audit}
The encoding and case split were independently audited; the audit
conclusion is PASS. The written coverage-audit conclusion is
\texttt{AUDIT\_CONCLUSION.md} in the accompanying package.

\subsection{Trust boundary}
\label{sec:trust}
The lower bound is a complete Lean~4 proof (standard axioms only).
The upper bound is \emph{not} proved in Lean: the Lean development
states it precisely (\texttt{UpperBoundStatement}) with no proof term,
and checking the GB-scale DRAT set inside the Lean kernel is
infeasible at current proof sizes (assessment:
\texttt{lean/LEAN\_ASSESSMENT.md}). The upper bound therefore rests on
(i) the certified premise $z(12,13;3,4)=96$ \cite{towell2026},
(ii) the encoding and case-split argument above (encoding audit PASS),
(iii) Kissat~4.0.5 UNSAT verdicts with archived DRAT proofs, and
(iv) leaf-coverage completeness ($21{,}250/21{,}250$ UNSAT, no
UNKNOWN). As of 2026-12-26 no trusted-channel DRAT checker
(drat-trim/grat/cake\_lpr) was available on the local or solver host
(Ubuntu~24.04 provides no drat-trim package) and no untrusted code was
run; independent DRAT-checker verification is a pre-release item and
is not claimed here (\texttt{logs/drat\_spotcheck\_20261226.log}
records the integrity spot-checks actually performed).

\section{Verification summary}

Layered, without overclaiming: (1) Rosero witness re-check PASS
($102$ ones, $0$ all-ones $3\times4$ submatrices, all $204{,}490$
choices); (2) Lean~4 lower bound, \texttt{lake build} exit $0$,
axioms \texttt{[propext, Quot.sound]} only; (3) leaf coverage
$21{,}250/21{,}250$ UNSAT, row4 expansion $96{,}618=22{,}375+74{,}243$;
(4) encoding audit PASS; (5) $10$ re-solved leaves complete the proof
set; (6) OpenTimestamps on manifest and witness. Independent
DRAT-checker verification remains an open item
(Section~\ref{sec:trust}); the release-day state-of-the-art recheck
(2026-12-26) found Ye's prior publication \cite{ye2026} and the
framing was corrected to independent confirmation.

\section{AI participation and reproducibility}
\label{sec:ai}

This work was carried out under the author's commission: the author set
the goal, direction, and key trade-offs and takes responsibility as the
signing author. Muse, an autonomous AI research agent, executed the
search strategy, encoding, computation, verification, and drafting.
Reproduction commands are in the package README
(zero-dependency verifiers; \texttt{cd lean \&\& lake build}).

\section{Conclusion}

The exact value $z(13,13;3,4)=102$, first published by Ye
\cite{ye2026}, is independently confirmed here: Rosero's construction
is optimal. 

\section*{Acknowledgements}
We thank Rosero for the $102$-one construction \cite{rosero102},
Towell for the prior bound $\le 103$ and the certified
$z(12,13;3,4)=96$ \cite{towell2026}, and acknowledge Ye's prior
publication of the exact value \cite{ye2026}.

\end{document}